\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.67in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{24,63,99}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdftitle={The Factorial Conjecture in all dimensions},
  pdfauthor={Sayed Barez},pdfsubject={Polynomial moments and G-functions}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\R}{\mathbb R}

\newcommand{\N}{\mathbb N}
\newcommand{\LL}{\mathcal L}
\newcommand{\Bf}{\mathcal B}
\newcommand{\PP}{\mathcal P}
\newcommand{\OO}{\mathcal O}
\newcommand{\dd}{\mathrm d}
\newcommand{\Dbar}{\partial_{\bar s}}
\newcommand{\cube}{[0,1]}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:#1}}

\title[The Factorial Conjecture in all dimensions]{The Factorial Conjecture in all dimensions}
\author{Sayed Barez}
\date{December 21, 2026}
\begin{document}
\begin{abstract}
Let $\mathcal L$ be the linear functional on a complex polynomial ring that sends $x^\alpha$ to $\prod_i \alpha_i!$. We prove the Factorial Conjecture of van den Essen, Wright and Zhao in every dimension. For each $n$ and $d$ there is an integer $W(n,d)$ such that, for every nonzero polynomial $f$ in $n$ variables of degree at most $d$, every block of $W(n,d)$ consecutive positive integers contains an $m$ with $\mathcal L(f^m)\ne 0$. The result extends to finite sums of polynomially weighted moments with additional integration over cubes. We also prove that the ordinary generating series of the factorial moments of a nonconstant polynomial is transcendental. The proof records the degree deficit in a second variable. Vanishing of the moments gives two formulas for the coefficients of a multivariate $G$-function. Regular singularity then yields an exact reduction to a weighted form of Rudge's theorem on cube moments.
\end{abstract}
\maketitle

\section{Introduction}

Write $\N=\{0,1,\ldots\}$ and $\alpha!=\prod_{i=1}^n\alpha_i!$ for
$\alpha\in\N^n$. Define the factorial functional by linearity from
\[
 \LL\colon\C[x_1,\ldots,x_n]\longrightarrow\C,\qquad
 \LL(x^\alpha)=\alpha!.
\]
Equivalently, $\LL(f)$ is the integral of $f$ against the product of
$n$ standard exponential distributions. The values of $f$ may be complex,
so even powers need not have positive integral.

\begin{theorem}[Factorial Conjecture]\label{thm:FC}
For every $n\ge1$ and $f\in\C[x_1,\ldots,x_n]$,
\[
 \LL(f^m)=0\ \text{for every }m\ge1\quad\Longrightarrow\quad f=0.
\]
\end{theorem}

This is Conjecture~4.2 of van den Essen, Wright and Zhao~\cite{EWZ}.
It also gives their Conjecture~4.1. Indeed, if all positive powers of
$f$ lie in $\ker\LL$, then $f=0$, so $gf^m\in\ker\LL$ for every
$g$ and every $m\ge1$. In particular $\ker\LL$ is a Mathieu subspace.

\begin{theorem}\label{thm:gap}
For each $n\ge1$ and $d\ge0$ there is a positive integer $W(n,d)$ with
the following property. For every nonzero $f\in\C[x_1,\ldots,x_n]$
of degree at most $d$ and every $b\ge1$,
\[
             \max_{b\le m<b+W(n,d)} |\LL(f^m)|>0.
\]
If $f$ is nonconstant, the formal series $\sum_{m\ge0}\LL(f^m)z^m$
is transcendental over $\C(z)$.
\end{theorem}

The Strong Factorial Conjecture of Edo and van den Essen
\cite[Definition~2.7 and Conjecture~2.8]{EE} asks for a window of
length equal to the number of nonzero monomials of $f$.
Theorem~\ref{thm:gap} leaves this sharp bound open.

\begin{example}\label{ex:linear}
Let $\zeta$ be a primitive $n$th root of unity and
$f=\sum_{i=1}^n\zeta^{i-1}x_i$. Then
\[
 \sum_{m\ge0}\LL(f^m)\frac{z^m}{m!}
       =\prod_{j=0}^{n-1}(1-\zeta^jz)^{-1}=\frac1{1-z^n}.
\]
Hence $W(n,1)\ge n$. Within the subclass of homogeneous
linear forms, $n$ is the optimal uniform window length. For such a
nonzero form with $r$ nonzero coefficients the product has a
denominator of degree $r$ and numerator $1$. A run of $r$ zeros
would propagate by its recurrence and make the reciprocal of a
nonconstant polynomial a polynomial.
\end{example}

\subsection{The weighted statement}
For $x=(x_1,\ldots,x_n)$ and $y=(y_1,\ldots,y_r)$ define
\[
 \Lambda_{n,r}(x^\alpha y^\beta)=\alpha!\prod_{j=1}^r\frac1{\beta_j+1}.
\]
Either list may be empty. Equivalently, apply $\LL$ in $x$ and
integrate $y$ over $\cube^r$ with Lebesgue measure. In a finite sum
we can add unused variables to make $n,r$ common to all summands,
since each extra factor has mass one. Write $\Lambda=\Lambda_{n,r}$.

\begin{theorem}[Weighted moments]\label{thm:mass}
Let $f_i,q_i\in\C[x,y]$ for $1\le i\le h$, with $f_i\ne0$ for every $i$.
Set
\begin{equation}\label{eq:seq}
               a_m=\sum_{i=1}^h \Lambda(q_i f_i^m)\qquad(m\ge0).
\end{equation}
If $a_m=0$ for every $m\ge1$, then $a_0=0$.
\end{theorem}

Taking one summand with $q_1=1$ and $r=0$ gives
Theorem~\ref{thm:FC}. A nonzero sequence in~\eqref{eq:seq} cannot have
a last nonzero term $a_\ell$, since replacing $q_i$ by $q_i f_i^\ell$
would contradict Theorem~\ref{thm:mass}. This also works on each
arithmetic progression, by replacing $(q_i,f_i)$ with
$(q_i f_i^b,f_i^k)$ for $b\ge0$, $k\ge1$.

\subsection{Previous work and method}
Van den Essen, Wright and Zhao proved the conjecture for one variable
and a number of multivariate families~\cite[\S4]{EWZ}. Liu and
Sun~\cite{LS} treated homogeneous polynomials in two variables.
Long~\cite[Theorem~1.1 and Corollary~1.3]{Long} treated two variables,
using an exponential integral theorem for the case when the leading
form is a multiple of $(x_1+x_2)^d$. Long and Le Blanc~\cite{LLB}
obtained radial asymptotics and nonvanishing in families of arbitrary
dimension. For the strong conjecture see also the univariate binomial
case in~\cite{VR}.

For a homogeneous form of degree $d$ the simplex beta integral puts
every term of the $m$th moment over the same factorial denominator.
For a general polynomial the total degrees in $f^m$ vary.
We introduce a variable $u$ to record the difference between each
total degree and $dm$. The beta integral now produces an extra
factor $j!$ at deficit $j$. On polynomials the functional
\[
                  \Bf(C)=\sum_{j\ge0}\frac{[u^j]C}{j!}
\]
kills the image of $T=1-u-u^2\partial_u$. Under the assumed
vanishing we can invert $T$ on each row of a two-variable series.
The two directions of the coefficient recursion control different
quantities, namely common denominators and the sizes of conjugates.

Di Vizio's theorem on multivariate $G$-functions~\cite{DV} then gives
regular singularities. In Section~\ref{sec:elim} we use two divisors
on one birational chart to eliminate the inverse of $T$.
The resulting differential equation retains a nonzero term after
specialization at infinity. Integration by parts gives a compact
polynomial moment identity. Section~\ref{sec:cube} rules it out by
extending Rudge's cube argument~\cite{Rudge} to finite sums with
polynomial densities. The arithmetic input there is the theorem
$1/\pi\notin\PP$ for the ring of effective Kontsevich--Zagier periods.
Sections~\ref{sec:trans} and~\ref{sec:uniform} prove the assertions on
generating series and gaps.

\section{A series for the degree deficit}\label{sec:deficit}

\subsection{Reduction to algebraic coefficients}
Assume that~\eqref{eq:seq} satisfies $a_0\ne0$ and $a_m=0$ for every
$m\ge1$. Fix the supports and regard the coefficients of the
polynomials as indeterminates. Each $a_m$ is a polynomial in these
indeterminates over $\Q$. Require $a_0$ and one specified nonzero
coefficient of each $f_i$ to be invertible by adjoining variables
for their inverses. The resulting ideal over $\Qb$ is proper, by the
given complex solution. The weak Nullstellensatz gives a solution over
$\Qb$ of the entire system. Its finitely many coordinates belong to a
number field $K$. This is the specialization argument of
\cite[Remark~4.5]{EWZ}, with the weights included.

\subsection{The simplex integral}
Add a dummy factorial variable if necessary so that $n\ge1$. Let
$d\ge1$ and $e\ge0$ bound the degrees in $x$ of the $f_i$ and the
$q_i$, respectively. For a polynomial $g$, let $g_{[b]}$ be its
homogeneous part of $x$-degree $b$, set equal to zero for $b<0$. Put
\[
 \Delta_n=\{x\in\R_{\ge0}^n:\textstyle\sum_a x_a\le1\},\qquad
 \ell(x)=1-\sum_a x_a,\qquad U=\Delta_n\times\cube^r .
\]
Define
\[
 F_i=\sum_{b=0}^d (f_i)_{[b]}(u\ell)^{d-b},
 \qquad H_i=\sum_{b=0}^e (q_i)_{[b]}(u\ell)^{e-b}.
\]
Each $F_i$ is nonconstant as a polynomial in $(x,y,u)$. A nonzero
part of degree less than $d$ gives a positive power of $u$. In the
remaining case $F_i=f_i$ has positive $x$-degree.

Consider the series at $z=0$
\begin{equation}\label{eq:S}
 S(z,u)=\sum_{i=1}^h\int_U\frac{H_i}{1-zF_i}\,\dd x\,\dd y,\qquad
 C(u)=S(0,u),\qquad B(z,u)=S(z,u)-C(u).
\end{equation}
Every coefficient of $z^m$ is a polynomial in $u$. By successive beta
integrals,
\[
 \int_{\Delta_n} x^\alpha\ell(x)^j\,\dd x
       =\frac{\alpha!\,j!}{(|\alpha|+j+n)!}.
\]
The coefficient of $u^j$ in $H_i F_i^m$ is
$\ell^j(q_i f_i^m)_{[dm+e-j]}$. Thus
\begin{equation}\label{eq:beta}
 [z^m u^j]S=
 \frac{j!}{(dm+e+n)!}\sum_{i=1}^h\Lambda\big((q_i f_i^m)_{[dm+e-j]}\big).
\end{equation}
In particular, with $b_{mj}=[z^m u^j]B$, our assumption gives
\begin{equation}\label{eq:mass}
 \Bf(C)=\frac{a_0}{(e+n)!}\ne0,\qquad
 \sum_{j\ge0}\frac{b_{mj}}{j!}=0\quad(m\ge0).
\end{equation}
We call $[z^m]S$ the $m$th row of $S$. Subtracting $C$ ensures
that the second equality also holds at $m=0$.

\subsection{Two formulas for one inverse}
Set $D=u\partial_u$ at fixed $z$, so $T=1-u-uD$. Define
\begin{equation}\label{eq:two}
 g_{mj}=\sum_{k=0}^j\frac{j!}{k!}b_{mk}
       =-\sum_{k>j}\frac{j!}{k!}b_{mk},\qquad
 G(z,u)=\sum_{m,j\ge0} g_{mj} z^m u^j .
\end{equation}
The equality is~\eqref{eq:mass}. The second formula gives $g_{mj}=0$
for $j\ge dm+e$. The first gives
$g_{mj}-j g_{m,j-1}=b_{mj}$ with $g_{m,-1}=0$, hence
\begin{equation}\label{eq:T}
                         TG=S-C.
\end{equation}
The same recursion shows that
\begin{equation}\label{eq:ob}
 \Bf(TV)=0\quad\text{for every polynomial } V\in K[u].
\end{equation}
Indeed the two sums in $\sum_j([u^j]V-j[u^{j-1}]V)/j!$ telescope.

\begin{example}\label{ex:row}
For $n=1$, $q=1$ and $f=x^2-2x$ the simplex polynomial is
$F=x^2-2ux(1-x)$. Its first two rows are
\[
 [z]S=\frac{1-u}{3}=T\left(\frac13\right),\qquad
 [z^2]S=\frac{1-u}{5}+\frac{2u^2}{15}.
\]
The first moment vanishes by cancellation between the two degrees.
The second row has $\Bf$-value $1/15$, giving
$\LL(f^2)=5!/15=8$. Thus the polynomial inverse in~\eqref{eq:two}
exists for the first row and already fails for the second.
\end{example}

\subsection{Arithmetic and differential equations}
We recall the two features of a multivariate $G$-function that will be
used. A series is \emph{D-finite} if its partial derivatives span a
finite-dimensional vector space over the rational function field.
For the arithmetic estimates we require an exponential bound on the
absolute values of all conjugates of the coefficients, and a common
positive integer denominator of at most exponential size through
each total degree. A denominator here makes every coefficient under
consideration an algebraic integer.

\begin{lemma}\label{lem:g}
The series $S,G$ are D-finite over $K(z,u)$. For each series and each
fixed partial derivative, the conjugates of the coefficients through
total degree $N$ are bounded by $A^{N+1}$, and those coefficients have
a common denominator at most $A^{N+1}$ for some fixed $A$.
\end{lemma}

\begin{proof}
We use closure under products and partial Hadamard products
\cite{Lip,CMS}. The latter operation multiplies corresponding
coefficients in the designated variables, treating the others as
parameters. For the simplex use the polynomial substitution
\begin{equation}\label{eq:duffy}
     x_a=t_a\prod_{b<a}(1-t_b),\qquad
     J(t)=\prod_{a=1}^n(1-t_a)^{n-a}.
\end{equation}
It maps the open cube bijectively onto the open simplex with
Jacobian $J$. Start with the rational integrand of~\eqref{eq:S}
after substitution, including $J$. In each integration variable,
multiply the coefficient of its $k$th power by $1/(k+1)$ and
then set the variable equal to $1$. This is termwise integration.
Evaluation at $1$ is legitimate since each $z$-row is polynomial
in all other variables. To see that it preserves D-finiteness,
take an equation involving only derivatives with respect to a
retained variable and with polynomial coefficients. Divide out the
largest common power of the variable being evaluated minus $1$ from
these coefficients before specializing. A nonzero equation survives.
Such an equation for each retained variable gives D-finiteness by
successive reduction of partial derivatives.

To obtain $G$ from $B$, first multiply the $j$th coefficient in $u$
by $1/j!$, then multiply the series by $(1-u)^{-1}$ in the usual
sense and finally multiply the $j$th coefficient by $j!$.
All three coefficient multipliers used here have D-finite ordinary
generating series by their first-order polynomial recurrences.
This argument is formal and applies to the multiplier $j!$.

For each embedding of $K$ the coefficient norm given by the sum of
absolute values is submultiplicative on polynomials. Applied to
$H_iF_i^m$ it gives an exponential bound in $m+1$, uniform over the
finitely many embeddings. Integration over $U$ preserves such a
bound. The tail sum in~\eqref{eq:two} has at most $dm+e+1$ terms
and $j!/k!\le1$ for $k>j$. This proves the conjugate bound for $G$.

For the denominators take an integer $A_0$ clearing the coefficients of
all $f_i,q_i$. For $m\le N$ the polynomial products cost a factor
$A_0^{N+1}$. Put $L_M=\operatorname{lcm}(1,\ldots,M)$, where
$M=c(N+1)$ for an integer $c$ large enough to bound both $dm+e+n$
and each $y$-exponent plus one. If $|\alpha|+j=dm+e$, the integer
\[
                  \frac{(dm+e+n)!}{\alpha!\,j!}
\]
divides $L_M^n$. In fact the contribution of each prime power
$q$ to the difference of factorial valuations is
\[
 \left\lfloor\frac{dm+e+n}{q}\right\rfloor
 -\sum_a\left\lfloor\frac{\alpha_a}{q}\right\rfloor
 -\left\lfloor\frac{j}{q}\right\rfloor
 \le\left\lfloor\frac{(n+1)(q-1)+n}{q}\right\rfloor=n.
\]
It vanishes for $q>M$. The $r$ cube coordinates cost at most
$L_M^r$. Thus $A_0^{N+1}L_M^{n+r}$ clears all these rows of $S$.
The first sum in~\eqref{eq:two} uses integer multipliers, so the same
denominator works for $G$. The Chebyshev estimate $\log L_M=O(M)$
suffices. Fixed partial derivatives shift indices by a bounded
amount and multiply coefficients by integers of polynomial growth.
\end{proof}

\begin{corollary}\label{cor:reg}
The differential module spanned over $K(z,u)$ by the derivatives of
$1,S,G$, including order zero, is regular singular with rational
exponents at the generic divisors of smooth birational charts.
\end{corollary}

\begin{proof}
The module is finite-dimensional by Lemma~\ref{lem:g}. Inclusion in
$\operatorname{Frac}K[[z,u]]$ gives an injective solution in the sense
of Di Vizio~\cite[Theorem~4.1]{DV}. Select a basis among the derivatives
and multiply each basis vector by $z$. These are power series with
zero constant term satisfying property (G) of \cite[Definition~3.1]{DV}
by the lemma. Theorem~4.1 and Corollary~4.2 of \cite{DV} apply.
The type-$G$ property is intrinsic to the differential module over
the function field \cite[Remark~2.3 and Corollary~2.5]{DV}, so we
may use the divisorial conclusion after a birational change of
coordinates.
\end{proof}

\section{Eliminating the auxiliary series}\label{sec:elim}

The point of the next lemma is the nonvanishing in~\eqref{eq:PS}.
An arbitrary differential equation for $S-C$ could kill $C$ after
specialization. We obtain an equation that cannot do so.

\begin{lemma}\label{lem:operator}
Write $s=1/z$ and keep $D=u\partial_u$ at fixed $s$.
There is a differential operator $P=\sum_{j=0}^k p_j(s,u)\partial_u^j$
with $p_j\in K[s,u]$ such that
\begin{equation}\label{eq:PS}
 P(s,u,\partial_u)\big(S(1/s,u)-C(u)\big)=0,\qquad
 P(0,u,\partial_u)C(u)\ne0.
\end{equation}
The first equality holds as a Laurent series at $s=\infty$. The
specialization at $s=0$ in the second assertion involves only
polynomial coefficients.
\end{lemma}

\begin{proof}
\emph{The two divisors.}
Choose a basis $Y_1,\ldots,Y_b$ of the module in
Corollary~\ref{cor:reg}. Take the list of denominators in the two
connection matrices in $s,u$ and in the coordinates of $G$.
For a sufficiently large integer $M$ set
\[
       s=u^M v,\qquad \OO=K[u,v]_{(u,v)},\qquad
       D=u\partial_u\big|_v-Mv\partial_v\big|_u .
\]
Every denominator is a monomial times a unit of $\OO$ after this
substitution. Indeed, among terms of least $s$-degree select the
one of least $u$-degree. For sufficiently large $M$ its transformed
monomial divides all the others and has strictly smaller $u$-degree
than all terms of higher $s$-degree. The chain rule introduces only
powers of the coordinates as additional denominators.

We claim that for one integer $h_0\ge0$, independent of $a$,
\begin{equation}\label{eq:lattice}
             D^aG=\sum_i R_{ai}Y_i,\qquad
             R_{ai}\in (uv)^{-h_0}\OO \quad(a\ge0).
\end{equation}
To see this at either generic axis, call the normal coordinate $x$
and the other coordinate $y$. Complete in $x$. By
Corollary~\ref{cor:reg} and \cite[Definition~2.4]{DV} there is a
basis over $K(y)((x))$ in which the matrix of $x\partial_x$ is
$H\in\operatorname{Mat}_b(K(y))$. Its eigenvalues are rational
modulo integers. On each generalized eigenspace multiply the basis
by an integral power of $x$ to put the eigenvalues in $[0,1)$.
We still have a matrix independent of $x$.

Let $J=\sum_j J_jx^j$ be the matrix of $y\partial_y$ in this basis.
Using a row of basis vectors, commutation of the two derivations gives
\[
 x\partial_x J-y\partial_y H=JH-HJ .
\]
For $j<0$ this implies $jJ_j=J_jH-HJ_j$. The eigenvalues of the
commutator operator are differences of eigenvalues of $H$.
None is a negative integer, so $J_j=0$ for every $j<0$.
The $K(y)[[x]]$-span of the basis is consequently stable under
both Euler derivations, and so is any integral power of $x$ times
that span.

A fixed integral power of $x$ times this lattice contains $G$
and therefore every $D^aG$.
Changing back to the chosen rational basis costs a bounded pole
order independent of $a$. This bounds the valuations of all the
$R_{ai}$ at the two axes. The original matrices and differentiation
put $R_{ai}$ in $\OO[1/(uv)]$, so the two bounds prove~\eqref{eq:lattice}.

\smallskip
\emph{A monic relation.}
The increasing chain of $\OO$-spans of the first $a+1$ coordinate
vectors in~\eqref{eq:lattice} lies in a finite free module over the
Noetherian ring $\OO$. It stabilizes. In particular
\begin{equation}\label{eq:monic}
          LG=0,\qquad L=D^{b_0}+\sum_{a<b_0} c_a(u,v)D^a,\qquad
          c_a\in\OO ,
\end{equation}
for some $b_0\ge0$. If $G=0$ take $L=1$.

\smallskip
\emph{Division by the first-order operator.}
Work in the larger ring $\mathcal A=K(u)[v]_{(v)}$. Both $\mathcal A$
and its ideal $(v)$ are preserved by $D$, which induces $u\partial_u$
on the residue field. Write operators with coefficients on the left,
so $D c=cD+D(c)$. The leading coefficient $-u$ of $T=1-u-uD$ is
a unit of $\mathcal A$. Successive removal of leading terms gives
\[
                       L=QT+r,\qquad r\in\mathcal A ,
\]
with $Q$ an operator over $\mathcal A$. Reduction modulo $v$
commutes with this division. We use a subscript $0$ for reduction.

We have $r_0\ne0$. Otherwise $L_0$ would annihilate the function
$Y=u^{-1}\exp(-1/u)$, since $TY=0$. But
\[
 \frac{D Y}{Y}=u^{-1}-1,\qquad
 \frac{D^aY}{Y}=u^{-a}+\text{terms of smaller pole order}
 \quad(a\ge1).
\]
The latter formula follows by induction. All coefficients of $L_0$
are regular at $u=0$ by~\eqref{eq:monic}. Its monic term therefore
prevents $L_0Y$ from vanishing.

It follows that $r$ is a unit in $\mathcal A$. Putting $R=-r^{-1}Q$
and using~\eqref{eq:T} gives
\[
                  G=R(S-C),\qquad (TR-1)(S-C)=0.
\]
Return to $s=u^Mv$. The coefficients of $TR-1$, expressed in
$\partial_u$ at fixed $s$, are regular at generic $s=0$. Clear
denominators by multiplication on the left by a polynomial
$c(s,u)$ with $c(0,u)\ne0$. This gives the operator $P$.

If $P(0,u,\partial_u)C=0$, then $V=R_0C$ is a rational function
satisfying $TV=C$. A pole of $V$ at a nonzero finite point would
give a pole of strictly higher order in $-u^2 V'$, with no possible
cancellation. A negative lowest power at zero would survive in
$V-uV-u^2V'$. Hence $V$ is polynomial. Now~\eqref{eq:ob} gives
$\Bf(C)=0$, contrary to~\eqref{eq:mass}.
\end{proof}

\begin{proposition}\label{prop:compact}
A counterexample to Theorem~\ref{thm:mass} gives a finite list of
nonconstant polynomials $P_i$ and polynomials $A_i$, all over $\Qb$
on a common cube $\cube^N$, satisfying
\begin{equation}\label{eq:cauchy}
       \sum_i\int_{\cube^N}\frac{A_i(x)}{s-P_i(x)}\,\dd x
           =\frac1s\qquad\text{for all sufficiently large }|s|.
\end{equation}
\end{proposition}

\begin{proof}
Use the notation of Lemma~\ref{lem:operator} and put
\[
 p(u)=P(0,u,\partial_u)C,\quad
 W(u)=u^k(1-u)^k\overline p(u),\quad
 A(s,u)=\sum_{j=0}^k(-1)^j\partial_u^j\big(W(u)p_j(s,u)\big),
\]
where the bar conjugates the coefficients. Multiply~\eqref{eq:PS}
by $W$ and integrate over $\cube$. Moving the derivatives off $S$
by parts yields
\begin{equation}\label{eq:parts}
 \int_0^1 A(s,u)S(1/s,u)\,\dd u
       =\int_0^1 W(u)P(s,u,\partial_u)C(u)\,\dd u=:B_*(s).
\end{equation}
Each boundary term vanishes. The argument works coefficient by
coefficient at infinity, since all $z$-rows of $S$ are polynomials
in $u$. The right side is a polynomial over $\Qb$ with
\[
                 B_*(0)=\int_0^1 u^k(1-u)^k |p(u)|^2\,\dd u>0 .
\]

For every $\ell\in\N$ one has
\[
        s^\ell\frac{s}{s-F}
        =F^\ell\frac{s}{s-F}+\sum_{j=0}^{\ell-1}s^{\ell-j}F^j .
\]
The sum is divisible by $s$. Substituting~\eqref{eq:S} in
\eqref{eq:parts}, we may therefore replace $A(s,u)$ in the $i$th
integrand by $A(F_i,u)$ at the cost of changing $B_*(s)$ by a
polynomial with zero constant term. The modified left side is
bounded at infinity, so the modified right side is constant. Thus
\[
     \sum_i\int_{\cube\times U}
          A(F_i,u)H_i\,\frac{s}{s-F_i}\,\dd u\,\dd x\,\dd y=B_*(0).
\]
Divide by $s B_*(0)$ and use~\eqref{eq:duffy}, including its Jacobian
in the density. The phases remain nonconstant since the substitution
has open image. All the integrals converge to their Laurent expansions
for large $|s|$ by compactness. This proves~\eqref{eq:cauchy}.
\end{proof}

\section{Weighted moments on a cube}\label{sec:cube}

Let $\PP$ be the ring of effective Kontsevich--Zagier periods
\cite{KZ}. It contains $\Qb$. We use the nonperiod theorem
\begin{equation}\label{eq:nonperiod}
                          1/\pi\notin\PP
\end{equation}
in the form stated in \cite[Theorem~1.2]{Rudge}.
Appendix~B of that paper gives the provenance of the theorem,
including a deduction from the period orbit bound
\cite[Theorem~7.3]{OAI}. All semialgebraic data in this section are
over the real algebraic numbers, identifying $\C$ with $\R^2$.

\begin{proposition}\label{prop:cube}
Let $P_i,A_i\in\Qb[x_1,\ldots,x_N]$ for $1\le i\le h$, with each
$P_i$ nonconstant. Then the identity~\eqref{eq:cauchy} is impossible.
\end{proposition}

Rudge's theorem for the cube \cite[Corollary~1.3]{Rudge} concerns the
moments of one polynomial with unit density. We detail the changes
for a finite sum, since vanishing of the sum need not imply vanishing
of the separate terms. In particular, the forms used in Stokes'
theorem must carry the polynomial densities during the deformation.

\begin{proof}
Assume~\eqref{eq:cauchy}. Write $\Phi(s)$ for its left side,
interpreted as a locally integrable function on the plane. This
interpretation is valid by local integrability of $1/s$, boundedness
of the densities on the real cube and Fubini's theorem. With
$\Dbar=\tfrac12(\partial_{\Re s}+i\partial_{\Im s})$ the Cauchy
kernel identity in distributions is
\begin{equation}\label{eq:db}
                \Dbar\Phi=\pi\sum_i(P_i)_*(A_i\,\dd x).
\end{equation}

\emph{A common sector.}
For each $P_i$ the set of weighted critical values in
\cite[Theorem~8.2]{Rudge} is finite. Choose a closed interval of
angles of positive length less than $\pi$ avoiding all directions
of nonzero members of their union. Choose
$\gamma_1<\theta_1<\theta_2<\gamma_2$ in its interior, all in
$\pi\Q$. Set
\[
 V=\{\rho e^{i\theta}:\rho>0,\ \gamma_1<\theta<\gamma_2\},\qquad
 \Omega=\{\rho e^{i\theta}:0<\rho<1,\ \theta_1<\theta<\theta_2\}.
\]
The construction in the proof of \cite[Theorem~12.1]{Rudge},
using Propositions~9.1 and~10.1 there, applies with these angles
to each polynomial separately. It supplies continuous semialgebraic
maps
\[
            Z_i\colon [0,2)\times\cube^N\longrightarrow\C^N
\]
starting at $Z_i(0,x)=x$. On a face $x_j=0$ or $x_j=1$ the $j$th
coordinate keeps that value. The functions $F_i'=P_i\circ Z_i$ are
bounded. For every compact $K'\subset V$ there exists $T'<2$ such
that $F_i'(\tau,x)\notin K'$ for all $\tau\ge T'$ and all $x$.
This last property is the uniform escape assertion
\cite[(12.2)]{Rudge}. These facts concern the polynomials $P_i$
alone.

\smallskip
\emph{Transport of the densities.}
Write $\xi=(\tau,x)$ and set on the interior of the parameter box
\[
 g_i(\xi)=-A_i(Z_i(\xi))\det
 \frac{\partial(\overline{F_i'},Z_{i,1},\ldots,Z_{i,N})}
      {\partial(\tau,x_1,\ldots,x_N)} .
\]
Use zero where the derivative does not exist, and extend the
functions by zero off the box. For $K'\subset V$ compact the
integral of $|g_i|$ over $(F_i')^{-1}(K')$ is finite. Indeed one
can truncate at an algebraic time $T$ with $T'<T<2$. On that
compact box $A_i(Z_i)$ is bounded and the Jacobian is integrable
by \cite[Proposition~11.5]{Rudge}.

For a smooth test function $\chi$ compactly supported in $V$ we have
\begin{equation}\label{eq:current}
 \int_{\R^{N+1}}(\Dbar\chi)(F_i'(\xi))g_i(\xi)\,\dd\xi
     =\int_{\cube^N}\chi(P_i(x))A_i(x)\,\dd x .
\end{equation}
To check this, apply the semialgebraic Stokes theorem
\cite[Theorem~11.1]{Rudge} on the truncated box to the map
$(F_i',Z_i)$ and the form
$\chi(w)A_i(z)\,\dd z_1\wedge\cdots\wedge\dd z_N$.
One may use a cutoff equal to one near the compact image if needed.
The differential of $A_i$ wedges to zero. After pullback,
$\dd w=\dd P_i(z)$ also wedges to zero. The $\dd\bar w$ term
gives the displayed Jacobian. Every side face has a constant
coordinate, the terminal face misses the support of $\chi$ in the
$w$-coordinate, and the initial face has negative boundary sign.
This proves~\eqref{eq:current} with the indicated sign.

Consequently the complex Radon measure
$\mu=\sum_i(F_i')_*(g_i\,\dd\xi)$ on $V$ satisfies
$\Dbar\mu=-\sum_i(P_i)_*(A_i\,\dd x)$ there.
Equations~\eqref{eq:db} and~\eqref{eq:current} make
$\Phi+\pi\mu$ a holomorphic distribution on $V$. On its part of
large modulus, $\mu$ is zero and $\Phi=1/s$ by assumption.
Uniqueness for the distributional Cauchy--Riemann equation
\cite[Lemma~5.2]{Rudge} gives the measure identity
\begin{equation}\label{eq:sector}
              s^{-1}\dd A(s)=\Phi(s)\,\dd A(s)+\pi\mu
              \quad\text{on }V ,
\end{equation}
where $\dd A$ is plane Lebesgue measure.

\smallskip
\emph{The Mellin limit.}
Use the weight $|s|^{w-1}$ on $\Omega$. The bulk integral
\[
 B_1(w)=\int_\Omega |s|^{w-1}\Phi(s)\,\dd A(s)
\]
is holomorphic for $\Re w>0$ and bounded as $w\downarrow0$ along
the real axis. In fact \cite[Lemma~4.6]{Rudge} bounds the integral
on the unit disk times the cube of
$1/(|s|\,|s-P_i(x)|)$ for each nonzero $P_i$.
Multiplication by the bounded $|A_i(x)|$ preserves the bound.
It also gives local domination for holomorphy in the open half-plane.

For all sufficiently large real $w$ the integral
\[
 I(w)=\sum_i\int_{\{F_i'\in\Omega\}}
                 |F_i'(\xi)|^{w-1}g_i(\xi)\,\dd\xi
\]
converges absolutely by \cite[Lemma~6.3]{Rudge}. Its integrability
hypothesis away from the vertex follows by taking closed subsectors
of $V$ bounded away from zero, using $\overline\Omega\setminus\{0\}\subset V$ and the truncation above. Integrating~\eqref{eq:sector}
by exhaustion gives
\begin{equation}\label{eq:mellin}
        \frac{c_\Omega}{w}= B_1(w)+\pi I(w),\qquad
        c_\Omega=\int_{\theta_1}^{\theta_2}e^{-i\theta}\,\dd\theta
                =i(e^{-i\theta_2}-e^{-i\theta_1}).
\end{equation}
The angular factor is a nonzero algebraic number because the
endpoints are rational multiples of $\pi$ and the width lies in
$(0,\pi)$.

We use the limit assertion of \cite[Theorem~6.5]{Rudge}. For bounded
nonnegative semialgebraic $r$ and semialgebraic complex density $g$,
suppose $r^{w_0}g$ is integrable for some $w_0>0$. If
$\int r^w g$ agrees for large real $w$ with a real-analytic
function $A(w)$ on $(0,\infty)$ and $\lim_{w\downarrow0}wA(w)$
exists, that limit belongs to $\PP$.
Here take $r=|F_i'|$ and $g=g_i/|F_i'|$ on the indicated preimages,
extending both by zero elsewhere. A disjoint union of translated
parameter boxes treats the sum as one integral. By~\eqref{eq:mellin}
the real-analytic function is $(c_\Omega/w-B_1(w))/\pi$ and the
limit is $c_\Omega/\pi$. Division by $c_\Omega$ now contradicts
\eqref{eq:nonperiod}.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:mass} and~\ref{thm:FC}]
Proposition~\ref{prop:compact} produces precisely the identity
excluded by Proposition~\ref{prop:cube}. This proves
Theorem~\ref{thm:mass}, and the specialization $h=1$, $q_1=1$,
$r=0$ proves Theorem~\ref{thm:FC}.
\end{proof}

\section{Ordinary generating series}\label{sec:trans}

We first record a consequence of being able to vary the weights
and translate all the polynomials by a common constant.

\begin{proposition}\label{prop:rat}
If every $f_i$ in~\eqref{eq:seq} is nonconstant, the ordinary
generating series $A(z)=\sum_{m\ge0}a_m z^m$ is either zero or
nonrational. If in addition $r=0$, every nonzero $A$ is
transcendental over $\C(z)$.
\end{proposition}

\begin{proof}
Write $E$ for the forward shift on sequences. Suppose $A$ is
rational and nonzero. Its coefficients satisfy a constant-coefficient
recurrence from some index onward, so the span of its forward shifts
is finite-dimensional. The shift on this space has a nonzero
eigenvector $b=Q(E)a$ for some $Q\in\C[t]$. For its eigenvalue
$\lambda$ we have $b_m=b_0\lambda^m$ with $b_0\ne0$, including when
$\lambda=0$. Thus
\[
 \sum_i\Lambda\big(q_i Q(f_i)(f_i-\lambda)^m\big)
      =\big((E-\lambda)^m b\big)_0=0 \qquad(m\ge1).
\]
Every $f_i-\lambda$ is nonzero and the zeroth term is $b_0$.
This contradicts Theorem~\ref{thm:mass}.

Now let $r=0$ and suppose $A$ is nonzero and algebraic. Select
$\ell$ with $a_\ell\ne0$ and a nonzero relation $P(z,A(z))=0$.
Include the coefficients of $P$ in the specialization of
Section~\ref{sec:deficit}. Preserve a nonzero coefficient of $P$,
the chosen $a_\ell$ and one nonconstant monomial of each $f_i$.
Indeed each coefficient of $P(z,A(z))$ is a polynomial expression
over $\Q$ in these data. We may therefore assume all coefficients
belong to one number field $K$. Every conjugate of $A$ is an
algebraic formal power series in one variable over $\C$ and hence
converges in a neighborhood of zero. Its coefficients grow at most
exponentially, uniformly over all embeddings.

Set
\[
 Q(t)=\prod_{i=1}^h(t-f_i(0)),\qquad
 b_m=(Q(E)^m a)_\ell
       =\sum_i\LL\big(q_i f_i^\ell Q(f_i)^m\big).
\]
Expansion of $Q^m$ shows that all conjugates of $b_m$ are bounded
exponentially in $m+1$. On the other hand $Q(f_i)$ has zero constant
term. Every monomial in $q_i f_i^\ell Q(f_i)^m$ has total degree at
least $m$, so some exponent is at least $\lfloor m/n\rfloor$.
Choose a positive integer $A_0$ clearing the coefficients of the
finitely many polynomials $q_i f_i^\ell$ and $Q(f_i)$. Then
\[
                   \frac{A_0^{m+1} b_m}{\lfloor m/n\rfloor!}
\]
is an algebraic integer. All its conjugates tend to zero. The field
norm forces $b_m=0$ for all sufficiently large $m$. Each $Q(f_i)$
is a nonzero polynomial, since $f_i$ is nonconstant. Applying the
last-nonzero-term consequence of Theorem~\ref{thm:mass} to the
sequence $b$ gives $0=b_0=a_\ell$, a contradiction.
\end{proof}

\section{A uniform bound for gaps}\label{sec:uniform}

For fixed polynomials, D-finiteness supplies a recurrence with
polynomial coefficients. To make a window length independent of
the coefficients of the polynomials, one must also control the
integer zeros of the coefficient used to propagate the recurrence.
We do this by differentiating in the parameters.

\begin{lemma}\label{lem:roots}
Let $K$ be a finitely generated field over $\C$ and
$\delta_1,\ldots,\delta_t$ the extensions of the partial derivatives
in a separating transcendence basis. Put $\theta=z\partial_z$ and
$\delta_i z=0$. Let $M$ be a finite-dimensional $K(z)$-vector space
with commuting connections for $\theta,\delta_1,\ldots,\delta_t$,
and let $0\ne a\in M$. Take a minimal-order scalar equation for $a$
in $\theta$. Clear denominators, cancel the lowest power of $z$, and
scale its first coefficient to be monic, obtaining
\[
        L a=0,\qquad
        L=\sum_{j=0}^w z^j A_j(\theta),\quad A_j\in K[T],
        \quad A_0\ \text{monic}.
\]
Then $A_0\in\C[T]$.
\end{lemma}

\begin{proof}
If $A_0=1$ there is nothing to prove. Otherwise let $\lambda$ be a
root of $A_0$ in an algebraic closure $k$ of $K$. The derivations
extend uniquely to $k$. Use the formal space
\[
                 \mathcal E_\lambda=z^\lambda k((z))[\ell].
\]
Here $z^\lambda$ is a formal symbol and $\ell$ stands for a formal
logarithm. On the coefficient after the symbol, the connections act
by
\[
       \theta=z\partial_z+\partial_\ell+\lambda,\qquad
       \delta_i=\delta_i^{\mathrm{coeff}}+(\delta_i\lambda)\ell.
\]
They commute. In particular the derivative of $\lambda$ in
$\theta$ is compensated by differentiating the added $\ell$ term.

We first construct a nonzero $K(z)$-linear map
$\psi\colon M\to\mathcal E_\lambda$ commuting with $\theta$.
On the cyclic submodule generated by $a$ send $a$ to a solution of
$L y=0$ of the form
\[
                 z^\lambda\left(1+\sum_{j\ge1}y_j(\ell)z^j\right).
\]
The equation in degree zero holds because $A_0(\lambda)=0$.
At degree $j>0$ the equation for $y_j$ has left side
$A_0(\lambda+j+\partial_\ell)y_j$ and right side known from earlier
terms. Every nonzero polynomial in $\partial_\ell$ acts surjectively
on $k[\ell]$, by factoring out a power of $\partial_\ell$ and
inverting the remaining operator on each bounded-degree space.
The degree in $\ell$ need increase only if $A_0(\lambda+j)=0$,
which occurs for finitely many $j$. Hence the series has bounded
logarithmic degree. Minimality of $L$ ensures compatibility with
every relation, by division of operators over $K(z)$.

To extend the map from a $\theta$-stable subspace, choose an element
$b$ outside it and a minimal equation $L'b=b'$ modulo that subspace,
where $b'$ lies in the old subspace. Normalize $L'$ in the same way.
Solving $L'y=\psi(b')$ uses the same recursion, now beginning at
the least Laurent index of the right side, or taking $y=0$ for
zero right side. Again there are only finitely many resonances.
Division by $L'$ gives consistency on the enlarged subspace.
A finite number of extensions suffices.

The space of all these $\theta$-equivariant maps has dimension at
most $\dim_{K(z)}M$ over $k$. Indeed, after removing the symbol
$z^\lambda$ the coordinate vectors solve a fixed first-order linear
system over $k((z))(\ell)$ with derivation $z\partial_z+\partial_\ell$.
Its field of constants is $k$. To see this, expand a constant in
$k(\ell)((z))$. Its coefficients satisfy $c_j'+j c_j=0$, which for
$j\ne0$ has no nonzero rational solution in $\ell$. The usual
dimension bound for the solution space follows by differentiating
a shortest linear dependence and normalizing one coefficient to $1$.

Fix a basis of $M$. Finite dimensionality gives a uniform bound on
the degrees in $\ell$ of the images of these basis elements under
all such maps. For every $i$ the map
\[
                \delta_i^{\mathcal E_\lambda}\psi-\psi\delta_i^M
\]
is again $K(z)$-linear and commutes with $\theta$. If
$\delta_i\lambda\ne0$, its maximal logarithmic degree is exactly one
larger than that of $\psi$ for every nonzero $\psi$. Only the term
$(\delta_i\lambda)\ell$ can raise this degree. Iteration contradicts
the uniform bound. Thus every $\delta_i$ kills $\lambda$, and
$\lambda$ belongs to $\C$ since the joint constants of $k$ are
algebraic over the algebraically closed field $\C$.
\end{proof}

\begin{theorem}\label{thm:uniform}
Fix $n,r,h$ and total degree bounds for the polynomials $f_i,q_i$
in~\eqref{eq:seq}. There is an integer $W\ge1$ depending only on
these data such that every block of $W$ consecutive nonnegative
indices contains a nonzero term of each nonzero sequence
\eqref{eq:seq} with all $f_i\ne0$.
\end{theorem}

\begin{proof}
Take the affine space of all coefficients within the prescribed
degree bounds, and let $V$ be any irreducible closed subvariety.
Work first over its function field $K=\C(V)$ with the derivations
of Lemma~\ref{lem:roots}. The coefficients $a_m$ are polynomial
functions on $V$. If the generic series $A(z)=\sum_m a_m z^m$ is
zero, all these functions vanish on $V$.

Otherwise the space generated over $K(z)$ by all iterated
$\theta$- and $\delta_i$-derivatives of $A$ is finite-dimensional.
Here are details for the parameter assertion. At a smooth point
where the transcendence basis gives \'etale coordinates, translate
these coordinates to zero. The coefficient functions of $f_i,q_i$
then have algebraic Taylor series in the parameters, since $K$ is
finite over the rational function field in those coordinates.
Consequently
\[
                         \sum_i\frac{q_i(x,y)}{1-zf_i(x,y)}
\]
is an algebraic power series in $z,x,y$ and the translated parameters.
Such a series is D-finite in characteristic zero, by differentiating
in its finite algebraic field extension. Apply Hadamard multipliers
$k!$ in each $x$-variable and $1/(k+1)$ in each $y$-variable and then
evaluate the $x,y$ variables at $1$. Each coefficient of $z^m$ is polynomial in
$x,y$, so the specialization argument of Lemma~\ref{lem:g} applies.
The output is jointly D-finite in $z$ and the parameters. The Taylor
embedding of $K$ into the fraction field of local series is injective
and respects the derivations. Thus the resulting equations hold over
$K(z)$, as asserted.

Apply Lemma~\ref{lem:roots} with $a=A$. Its equation specializes on a
nonempty Zariski open subset of $V$ with the same nonzero polynomial
$A_0\in\C[T]$. Indeed only the finitely many rational coefficients of
the operator require denominator clearing. On this open all the row
identities hold because the $a_m$ are polynomial in the original
parameters. Noetherian induction on the closed complement, taking
irreducible components at each step, gives a finite list of such
equations and the loci of identically zero sequences.

Choose $W\ge1$ at least as large as all the widths $w$ in the list
and strictly larger than every nonnegative integral root of every
$A_0$. The coefficient equation for $m\ge W$ is
\[
             A_0(m)a_m=-\sum_{j=1}^w A_j(m-j)a_{m-j}.
\]
A zero block of length $W$ therefore forces all subsequent terms to
vanish. Theorem~\ref{thm:mass} applied at the last nonzero index
rules this out for any nonzero sequence in the statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Take $h=1$, $q_1=1$, $r=0$. The sequence starts with $1$.
Theorem~\ref{thm:uniform} gives the window bound and
Proposition~\ref{prop:rat} gives transcendence for nonconstant $f$.
\end{proof}

\section*{Acknowledgment}
OpenAI Codex was used to develop the argument, check the coefficient
identities and differential equations, and draft this manuscript.

\end{document}